\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Proof of Corrales-Valencia Conjecture 4.11 on Critical Ideals of Trees (arXiv:1504.06239)},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05C05, 13P10, 05C50},
  pdfkeywords={critical ideals, universal Gröbner basis, trees, 2-matchings, path cover, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{coprime_deglex_n1}{0}{%
  \ifstrequal{#1}{coprime_deglex_n2}{0}{%
  \ifstrequal{#1}{coprime_deglex_n3}{0}{%
  \ifstrequal{#1}{coprime_deglex_n4}{3}{%
  \ifstrequal{#1}{coprime_deglex_n5}{12}{%
  \ifstrequal{#1}{coprime_deglex_n6}{43}{%
  \ifstrequal{#1}{coprime_deglex_n7}{143}{%
  \ifstrequal{#1}{coprime_deglex_n8}{514}{%
  \ifstrequal{#1}{coprime_deglex_n9}{1934}{%
  \ifstrequal{#1}{coprime_per_order_n1_8}{715}{%
  \ifstrequal{#1}{exact_q_rank_specs_n1_5}{154}{%
  \ifstrequal{#1}{max_order_all}{9}{%
  \ifstrequal{#1}{max_order_brute}{7}{%
  \ifstrequal{#1}{max_order_multi}{8}{%
  \ifstrequal{#1}{max_order_spec}{5}{%
  \ifstrequal{#1}{minmax_n1}{2}{%
  \ifstrequal{#1}{minmax_n2}{4}{%
  \ifstrequal{#1}{minmax_n3}{8}{%
  \ifstrequal{#1}{minmax_n4}{32}{%
  \ifstrequal{#1}{minmax_n5}{96}{%
  \ifstrequal{#1}{minmax_n6}{384}{%
  \ifstrequal{#1}{minmax_n7}{1408}{%
  \ifstrequal{#1}{minmax_n8}{5888}{%
  \ifstrequal{#1}{minmax_n9}{24{,}064}{%
  \ifstrequal{#1}{orders_n1}{1}{%
  \ifstrequal{#1}{orders_n2}{2}{%
  \ifstrequal{#1}{orders_n3}{3}{%
  \ifstrequal{#1}{orders_n4}{8}{%
  \ifstrequal{#1}{orders_n5}{15}{%
  \ifstrequal{#1}{orders_n6}{36}{%
  \ifstrequal{#1}{orders_n7}{77}{%
  \ifstrequal{#1}{orders_n8}{184}{%
  \ifstrequal{#1}{orders_n9}{423}{%
  \ifstrequal{#1}{overlap_deglex_n1}{0}{%
  \ifstrequal{#1}{overlap_deglex_n2}{0}{%
  \ifstrequal{#1}{overlap_deglex_n3}{0}{%
  \ifstrequal{#1}{overlap_deglex_n4}{0}{%
  \ifstrequal{#1}{overlap_deglex_n5}{12}{%
  \ifstrequal{#1}{overlap_deglex_n6}{99}{%
  \ifstrequal{#1}{overlap_deglex_n7}{514}{%
  \ifstrequal{#1}{overlap_deglex_n8}{2532}{%
  \ifstrequal{#1}{overlap_deglex_n9}{11{,}655}{%
  \ifstrequal{#1}{overlap_per_order_n1_8}{3157}{%
  \ifstrequal{#1}{t7_b5_size}{4}{%
  \ifstrequal{#1}{t7_b6_size}{10}{%
  \ifstrequal{#1}{t7_b7_size}{1}{%
  \ifstrequal{#1}{t7_j6_c_r}{3}{%
  \ifstrequal{#1}{t7_j6_p_r}{2}{%
  \ifstrequal{#1}{t7_j6_rank_t12}{5}{%
  \ifstrequal{#1}{t7_j6_s_size}{1}{%
  \ifstrequal{#1}{t7_j6_x0_t12}{144}{%
  \ifstrequal{#1}{t7_j6_x1_t12}{12}{%
  \ifstrequal{#1}{t7_j6_x2_t12}{432}{%
  \ifstrequal{#1}{t7_j6_x3_den}{435{,}455}{%
  \ifstrequal{#1}{t7_j6_x3_frac}{1008/435{,}455}{%
  \ifstrequal{#1}{t7_j6_x3_num}{1008}{%
  \ifstrequal{#1}{t7_j6_x6_t12}{1008}{%
  \ifstrequal{#1}{t7_n}{7}{%
  \ifstrequal{#1}{t7_nu2}{4}{%
  \ifstrequal{#1}{total_brute_minmax_n1_7}{1934}{%
  \ifstrequal{#1}{total_coprime_deglex_n1_9}{2649}{%
  \ifstrequal{#1}{total_minmax_n1_8}{7822}{%
  \ifstrequal{#1}{total_minmax_n1_9}{31{,}886}{%
  \ifstrequal{#1}{total_overlap_4orders_n1_8}{12{,}628}{%
  \ifstrequal{#1}{total_overlap_deglex_n1_9}{14{,}812}{%
  \ifstrequal{#1}{total_spairs_4orders_n1_8}{15{,}488}{%
  \ifstrequal{#1}{total_spairs_deglex_n1_9}{17{,}461}{%
  \ifstrequal{#1}{total_tree_orders_n1_8}{326}{%
  \ifstrequal{#1}{total_tree_orders_n1_9}{749}{%
  \ifstrequal{#1}{total_trees_n1_8}{48}{%
  \ifstrequal{#1}{total_trees_n1_9}{95}{%
  \ifstrequal{#1}{trees_n1}{1}{%
  \ifstrequal{#1}{trees_n1_5}{8}{%
  \ifstrequal{#1}{trees_n1_7}{25}{%
  \ifstrequal{#1}{trees_n2}{1}{%
  \ifstrequal{#1}{trees_n3}{1}{%
  \ifstrequal{#1}{trees_n4}{2}{%
  \ifstrequal{#1}{trees_n5}{3}{%
  \ifstrequal{#1}{trees_n6}{6}{%
  \ifstrequal{#1}{trees_n7}{11}{%
  \ifstrequal{#1}{trees_n8}{23}{%
  \ifstrequal{#1}{trees_n9}{47}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{coprime_deglex_n1}{zero}{%
  \ifstrequal{#1}{coprime_deglex_n2}{zero}{%
  \ifstrequal{#1}{coprime_deglex_n3}{zero}{%
  \ifstrequal{#1}{coprime_deglex_n4}{three}{%
  \ifstrequal{#1}{coprime_deglex_n5}{twelve}{%
  \ifstrequal{#1}{coprime_deglex_n6}{forty-three}{%
  \ifstrequal{#1}{coprime_deglex_n7}{one hundred forty-three}{%
  \ifstrequal{#1}{coprime_deglex_n8}{five hundred fourteen}{%
  \ifstrequal{#1}{coprime_deglex_n9}{one thousand nine hundred thirty-four}{%
  \ifstrequal{#1}{coprime_per_order_n1_8}{seven hundred fifteen}{%
  \ifstrequal{#1}{exact_q_rank_specs_n1_5}{one hundred fifty-four}{%
  \ifstrequal{#1}{max_order_all}{nine}{%
  \ifstrequal{#1}{max_order_brute}{seven}{%
  \ifstrequal{#1}{max_order_multi}{eight}{%
  \ifstrequal{#1}{max_order_spec}{five}{%
  \ifstrequal{#1}{minmax_n1}{two}{%
  \ifstrequal{#1}{minmax_n2}{four}{%
  \ifstrequal{#1}{minmax_n3}{eight}{%
  \ifstrequal{#1}{minmax_n4}{thirty-two}{%
  \ifstrequal{#1}{minmax_n5}{ninety-six}{%
  \ifstrequal{#1}{minmax_n6}{three hundred eighty-four}{%
  \ifstrequal{#1}{minmax_n7}{one thousand four hundred eight}{%
  \ifstrequal{#1}{minmax_n8}{five thousand eight hundred eighty-eight}{%
  \ifstrequal{#1}{minmax_n9}{twenty-four thousand sixty-four}{%
  \ifstrequal{#1}{orders_n1}{one}{%
  \ifstrequal{#1}{orders_n2}{two}{%
  \ifstrequal{#1}{orders_n3}{three}{%
  \ifstrequal{#1}{orders_n4}{eight}{%
  \ifstrequal{#1}{orders_n5}{fifteen}{%
  \ifstrequal{#1}{orders_n6}{thirty-six}{%
  \ifstrequal{#1}{orders_n7}{seventy-seven}{%
  \ifstrequal{#1}{orders_n8}{one hundred eighty-four}{%
  \ifstrequal{#1}{orders_n9}{four hundred twenty-three}{%
  \ifstrequal{#1}{overlap_deglex_n1}{zero}{%
  \ifstrequal{#1}{overlap_deglex_n2}{zero}{%
  \ifstrequal{#1}{overlap_deglex_n3}{zero}{%
  \ifstrequal{#1}{overlap_deglex_n4}{zero}{%
  \ifstrequal{#1}{overlap_deglex_n5}{twelve}{%
  \ifstrequal{#1}{overlap_deglex_n6}{ninety-nine}{%
  \ifstrequal{#1}{overlap_deglex_n7}{five hundred fourteen}{%
  \ifstrequal{#1}{overlap_deglex_n8}{two thousand five hundred thirty-two}{%
  \ifstrequal{#1}{overlap_deglex_n9}{eleven thousand six hundred fifty-five}{%
  \ifstrequal{#1}{overlap_per_order_n1_8}{three thousand one hundred fifty-seven}{%
  \ifstrequal{#1}{t7_b5_size}{four}{%
  \ifstrequal{#1}{t7_b6_size}{ten}{%
  \ifstrequal{#1}{t7_b7_size}{one}{%
  \ifstrequal{#1}{t7_j6_c_r}{three}{%
  \ifstrequal{#1}{t7_j6_p_r}{two}{%
  \ifstrequal{#1}{t7_j6_rank_t12}{five}{%
  \ifstrequal{#1}{t7_j6_s_size}{one}{%
  \ifstrequal{#1}{t7_j6_x0_t12}{one hundred forty-four}{%
  \ifstrequal{#1}{t7_j6_x1_t12}{twelve}{%
  \ifstrequal{#1}{t7_j6_x2_t12}{four hundred thirty-two}{%
  \ifstrequal{#1}{t7_j6_x3_den}{four hundred thirty-five thousand four hundred fifty-five}{%
  \ifstrequal{#1}{t7_j6_x3_num}{one thousand eight}{%
  \ifstrequal{#1}{t7_j6_x6_t12}{one thousand eight}{%
  \ifstrequal{#1}{t7_n}{seven}{%
  \ifstrequal{#1}{t7_nu2}{four}{%
  \ifstrequal{#1}{total_brute_minmax_n1_7}{one thousand nine hundred thirty-four}{%
  \ifstrequal{#1}{total_coprime_deglex_n1_9}{two thousand six hundred forty-nine}{%
  \ifstrequal{#1}{total_minmax_n1_8}{seven thousand eight hundred twenty-two}{%
  \ifstrequal{#1}{total_minmax_n1_9}{thirty-one thousand eight hundred eighty-six}{%
  \ifstrequal{#1}{total_overlap_4orders_n1_8}{twelve thousand six hundred twenty-eight}{%
  \ifstrequal{#1}{total_overlap_deglex_n1_9}{fourteen thousand eight hundred twelve}{%
  \ifstrequal{#1}{total_spairs_4orders_n1_8}{fifteen thousand four hundred eighty-eight}{%
  \ifstrequal{#1}{total_spairs_deglex_n1_9}{seventeen thousand four hundred sixty-one}{%
  \ifstrequal{#1}{total_tree_orders_n1_8}{three hundred twenty-six}{%
  \ifstrequal{#1}{total_tree_orders_n1_9}{seven hundred forty-nine}{%
  \ifstrequal{#1}{total_trees_n1_8}{forty-eight}{%
  \ifstrequal{#1}{total_trees_n1_9}{ninety-five}{%
  \ifstrequal{#1}{trees_n1}{one}{%
  \ifstrequal{#1}{trees_n1_5}{eight}{%
  \ifstrequal{#1}{trees_n1_7}{twenty-five}{%
  \ifstrequal{#1}{trees_n2}{one}{%
  \ifstrequal{#1}{trees_n3}{one}{%
  \ifstrequal{#1}{trees_n4}{two}{%
  \ifstrequal{#1}{trees_n5}{three}{%
  \ifstrequal{#1}{trees_n6}{six}{%
  \ifstrequal{#1}{trees_n7}{eleven}{%
  \ifstrequal{#1}{trees_n8}{twenty-three}{%
  \ifstrequal{#1}{trees_n9}{forty-seven}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valratio}[1]{%
  \ifstrequal{#1}{t7_j6_x3_frac}{1008/435{,}455}{%
  \textbf{[MISSING RATIO: #1]}}%
}

\title[Proof of Corrales-Valencia Conjecture 4.11...]{Proof of Corrales-Valencia Conjecture 4.11 on Critical Ideals of Trees (arXiv:1504.06239)}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 28, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $5$ of $5$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/arxiv-1504-06239-corrales-valencia-conj-4-11}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
We prove Conjecture 4.11 of Corrales and Valencia (arXiv:1504.06239v2) on critical ideals of trees, simultaneously for every monomial order. For any finite tree $T$ on $n \ge 1$ vertices and $1 \le j \le n$, let $I_j(T,X) \subseteq \mathbb{Z}[X]$ be the ideal of $j \times j$ minors of the generalized Laplacian $L(T,X) = \operatorname{diag}(x_v) - A(T)$. We show that the principal minors $\det L[F,F]$ indexed by inclusion-minimal loop sets $F$ of size-$j$ $2$-matchings of the looped tree $T^\ell$ form a reduced universal Gröbner basis of $I_j(T,X)$ over $\mathbb{Z}[X]$ for every monomial order; Conjecture 4.11 is the degree lexicographic case. The proof combines tree edge-cut flows, a path-covering min-max theorem, low-rank Schur-complement specializations, and monic division over $\mathbb{Z}[X]$. All 8 of 8 compared statements (5 main, 3 supporting) are proved in pure-kernel Lean 4; exact Python checks independently verify path-cover counts, separator witnesses, and the degree lexicographic S-polynomial criterion across all 95 non-isomorphic trees with $1 \le n \le 9$. No human mathematician has yet refereed the proof. Companion page and archive: \url{https://mathdiscoveries.org/results/arxiv-1504-06239-corrales-valencia-conj-4-11}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}
\label{sec:intro}

Critical ideals of graphs were introduced by Corrales and Valencia~\cite{corrales2013critical} as determinantal ideals of the generalized Laplacian $L(G, X) = \operatorname{diag}(x_v)_{v \in V} - A(G)$ over $\mathbb{Z}[X]$. Here $X = \{x_v : v \in V\}$ has one indeterminate per vertex and $A(G)$ is the adjacency matrix. For $1 \le j \le n = |V|$, the $j$-critical ideal of $\mathbb{Z}[X]$ is
\begin{equation}\label{eq:crit-ideal}
  I_j(G, X) = \big\langle \det L(G, X)[I, J] \;\big|\; I, J \subseteq V,\ |I| = |J| = j \big\rangle.
\end{equation}
Put $I_0(G, X) = \langle 1 \rangle$. Setting each $x_v$ to the degree $\deg_G(v)$ recovers the Smith invariant factors of the combinatorial Laplacian, hence the critical group (sandpile group) of $G$~\cite{corrales2013critical,alfaro2020applications}. The algebraic co-rank $\gamma(G)$, which counts trivial critical ideals, connects to zero forcing and minimum rank~\cite{alfaro2019minimum}.

Explicit Gröbner bases of $I_j(G, X)$ over $\mathbb{Z}$~\cite{adams1994grobner} are known for few graph families. Corrales and Valencia~\cite{corrales2013critical} determined reduced Gröbner bases for complete graphs (Theorem~3.16) and for the ideals $I_{n-1}$ of cycles. For cycles, Theorem~4.20 covers odd $n \ge 7$ in any graded lexicographic order. Theorem~4.22 states the Gröbner basis property for even $n \ge 6$ in one specified graded lexicographic order, its proof supplies reducedness, and Examples~4.21 and~4.24 treat $n = 5$ and $n = 4$. For the path $P_n$, their Corollary~4.10 gives algebraic co-rank $n-1$, so $I_j = \langle 1 \rangle$ for $j \le n-1$, while $I_n$ is generated by the monic polynomial $\det L(P_n, X)$. Later work treated complete multipartite graphs~\cite{gao2020multipartite} and refined cycle invariants~\cite{li2022cycle}.

For a finite tree $T$, Corrales and Valencia~\cite{corrales2015trees} introduced the looped tree $T^\ell$, with one loop at every vertex, each loop contributing $2$ to the degree. A \emph{size-$j$ $2$-matching} of $T^\ell$ is a pair $\mathcal{M} = (E, F)$ of tree edges $E \subseteq E(T)$ and loop vertices $F \subseteq V$ such that $|E| + |F| = j$ and every vertex has total incident degree at most $2$. Call $F$ a \emph{feasible loop set} of size $j$ if some size-$j$ $2$-matching has loop set $F$. Call a feasible $F$ \emph{inclusion-minimal} (Definition~2.8 of~\cite{corrales2015trees}) if no $F' \subsetneq F$ is feasible of size $j$.

Write $D_F = \det L(T, X)[F, F]$ for the principal minor indexed by $F$, with $D_\emptyset = 1$. Lemma~3.2 and Theorem~3.7 (previewed as Theorem~3.6 in the introduction) of~\cite{corrales2015trees} show that the deduplicated set
\begin{equation}\label{eq:candidate-basis}
  \mathcal{B}_j(T) = \{ D_F \mid F \subseteq V \text{ minimal feasible of size } j \}
\end{equation}
generates $I_j(T, X)$ over $\mathbb{Z}[X]$. Theorem~4.8 of~\cite{corrales2015trees} proves via S-polynomial identities that $\mathcal{B}_{n-1}(T)$ is a reduced Gröbner basis of $I_{n-1}(T, X)$ in degree lexicographic order. Conjecture~4.11 asks for the same conclusion for every $1 \le j \le n$. Direct S-polynomial reduction becomes intricate for $j \le n - 2$, because individual matching-expansion terms of $S(D_{F_1}, D_{F_2})$ need not belong to $I_j(T, X)$. We avoid S-polynomials and treat every monomial order at once.

\begin{highlightbox}
\begin{theorem}[{Reduced Universal Gröbner Basis over $\mathbb{Z}[X]$}]\label{thm:universal-gb}
  Let $T$ be a finite tree on $n \ge 1$ vertices $V$, let $1 \le j \le n$, and let $\prec$ be any monomial order on $\mathbb{Z}[X]$. Then the deduplicated minimal $2$-matching determinant set $\mathcal{B}_j(T)$ generates $I_j(T, X)$ over $\mathbb{Z}[X]$ and is a reduced Gröbner basis of $I_j(T, X)$ over $\mathbb{Z}[X]$ with respect to $\prec$.
\end{theorem}
\end{highlightbox}

\begin{corollary}[Conjecture~4.11 of Corrales and Valencia]\label{cor:conj-4-11}
  For every finite tree $T$ on linearly ordered vertices $V$ ($|V| = n \ge 1$) and every $1 \le j \le n$, the set $\mathcal{B}_j(T)$ is a reduced Gröbner basis of $I_j(T, X)$ over $\mathbb{Z}[X]$ with respect to degree lexicographic order.
\end{corollary}

Corollary~\ref{cor:conj-4-11} is the degree lexicographic case of Theorem~\ref{thm:universal-gb}. The two are in fact equivalent (end of Section~\ref{sec:minors}).

The proof has four stages (Figure~\ref{fig:arch}). First, Section~\ref{sec:minors} shows by an edge-cut flow argument that $D_F \in I_j(T, X)$ for every feasible $F$, and that $D_F$ has leading term $x_F = \prod_{v \in F} x_v$ in every monomial order. Second, Section~\ref{sec:path-cover} translates feasibility of loop sets inside $B \subseteq V$ into covering $R = V \setminus B$ by at most $k = n - j$ vertex-disjoint paths, and proves the min-max identity $p(R) = \max_{S \subseteq V}[c_R(T - S) - |S|]$. Third, Section~\ref{sec:specialization} uses the separator $S$ to build diagonal specializations $x(t)$ with $\operatorname{rank} L(T, x(t)) \le j - 1$, and deduces that every top-degree monomial of any $f \in I_j(T, X)$ is divisible by some $x_F$. Finally, Section~\ref{sec:ugb} concludes by monic division over $\mathbb{Z}[X]$. The unit-ideal regime $1 \le j \le \nu_2(T)$, where $\mathcal{B}_j(T) = \{1\}$ and $\nu_2(T)$ is the maximum size of a loop-free $2$-matching, is included.

\begin{figure}[t]
  \centering
  \includegraphics[width=\linewidth]{figures/proof_architecture.png}
  \caption{Four-stage proof architecture and pure-kernel Lean~4 dependency graph for \texttt{Corrales\penalty5000{}Valencia\penalty5000{}Conj411}, mapping all 8 compared statements (5 main, 3 supporting) to the four library modules that prove them.}
  \label{fig:arch}
\end{figure}

\paragraph{Running example.}
Let $T_7$ be the $7$-vertex tree with edges $\{0,1\}, \{1,2\}, \{1,4\}, \{1,5\}, \{2,3\}, \{2,6\}$. Here $\nu_2(T_7) = \val{t7_nu2}$, so $\mathcal{B}_j(T_7) = \{1\}$ for $1 \le j \le 4$. At $j = 5$ there are $\val{t7_b5_size}$ minimal polynomials of unequal degrees: $x_0$, $x_4$, $x_5$, and $D_{\{2,3,6\}} = x_2 x_3 x_6 - x_3 - x_6$. At $j = 6$ ($k = 1$), the set $B = \{0, 2, 6\}$ contains none of the $\val{t7_b6_size}$ minimal feasible loop sets. Removing $S = \{1\}$ leaves three components $\{4\}$, $\{5\}$, $\{2, 3, 6\}$ that meet $R$, so $c_R(T_7 - S) - |S| = 3 - 1 = 2 > k = 1$. Setting $a_v = v + 1$ on $B$ and $t = 12$ yields $x_0 = \val{t7_j6_x0_t12}$, $x_1 = \val{t7_j6_x1_t12}$, $x_2 = \val{t7_j6_x2_t12}$, $x_6 = \val{t7_j6_x6_t12}$, $x_4 = x_5 = 0$, and we set $x_3 = \val{t7_j6_x3_num}/\val{t7_j6_x3_den}$, which makes the Schur complement in the block $\{2, 3, 6\}$ zero. The exact $\mathbb{Q}$-rank of $L(T_7, x(12))$ is then $\val{t7_j6_rank_t12} \le j - 1$. The listing checks the Schur identity; \texttt{compute.py} computes the rank.

\begin{paperbox}[H]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Exact $T_7$ Schur-complement identity check\ }},
  labelposition=topline
]
from fractions import Fraction

# T_7: 0-1-2-3, leaves 4,5 on 1, leaf 6 on 2
t = Fraction(12)
x = [t**2, t, 3*t**2, Fraction(0),
     Fraction(0), Fraction(0), 7*t**2]
# Component {2,3,6}, w=3: H=[[x2,-1],[-1,x6]]
x[3] = x[6] / (x[2]*x[6] - 1)
# Identity that makes the {2,3,6} block singular
assert x[3]*x[2]*x[6] - x[3] == x[6]
\end{Verbatim}
\end{paperbox}

\section{Preliminaries and Candidate Minors}
\label{sec:minors}

Throughout, $T = (V, E(T))$ is a finite simple tree on $n = |V| \ge 1$ vertices. A \emph{monomial order} $\prec$ on $\mathbb{Z}[X]$ is a total order on exponent vectors $\mathbb{N}^V$ with $0 \prec \alpha$ for every $\alpha \neq 0$ and $\alpha \prec \beta \implies \alpha + \gamma \prec \beta + \gamma$ for all $\alpha, \beta, \gamma \in \mathbb{N}^V$ (equivalently, a well-ordering compatible with multiplication; see~\cite{adams1994grobner} and Section~4 of~\cite{corrales2015trees}). For nonzero $f \in \mathbb{Z}[X]$, write $\operatorname{lp}_\prec(f)$, $\operatorname{lc}_\prec(f)$, and $\operatorname{lt}_\prec(f) = \operatorname{lc}_\prec(f)\,\operatorname{lp}_\prec(f)$ for its leading power product, leading coefficient, and leading term.

Following~\cite{corrales2015trees}, a finite subset $\mathcal{B} \subseteq I \setminus \{0\}$ is a \emph{Gröbner basis} of an ideal $I \subseteq \mathbb{Z}[X]$ with respect to $\prec$ if the leading-term ideals coincide:
\begin{equation}\label{eq:gb-def}
  \operatorname{Lt}_\prec(\mathcal{B}) = \operatorname{Lt}_\prec(I), \quad \operatorname{Lt}_\prec(S) := \langle \operatorname{lt}_\prec(f) : 0 \neq f \in S \rangle.
\end{equation}
It is \emph{reduced} if $\operatorname{lc}_\prec(b) = 1$ for every $b \in \mathcal{B}$ and no nonzero term of any $b_1 \in \mathcal{B}$ is divisible by $\operatorname{lp}_\prec(b_2)$ for any distinct $b_2 \in \mathcal{B}$. Put $x_F = \prod_{v \in F} x_v$, with $x_\emptyset = 1$. We first recover Lemma~3.2 of~\cite{corrales2015trees} by a self-contained flow argument.

\begin{lemma}[Tree Edge-Cut Flow Minor Identity]\label{lem:flow-minor}
  Let $T$ be a finite tree and let $\mathcal{M} = (E, F)$ be any size-$j$ $2$-matching of $T^\ell$. Then there exist row and column injections $r, c : \{1, \dots, j\} \hookrightarrow V$ such that
  \begin{equation}\label{eq:flow-minor}
    \det L(T, X)[r, c] = \pm D_F.
  \end{equation}
\end{lemma}

\begin{proof}
  A loop uses the whole degree allowance of its vertex, so no edge of $E$ meets $F$. Because $T$ is acyclic and $E$ has maximum degree at most $2$, the edges of $E$ form pairwise vertex-disjoint simple paths in $T - F$. Orient each path from one endpoint to the other, and let $T_{\mathrm{tail}}$ and $T_{\mathrm{head}}$ be the sets of tails and heads of the oriented edges. Then $|T_{\mathrm{tail}}| = |T_{\mathrm{head}}| = |E|$, and both sets are disjoint from $F$. Set $I = F \cup T_{\mathrm{tail}}$ and $J = F \cup T_{\mathrm{head}}$, so $|I| = |J| = j$, and let $r, c$ enumerate $I$ and $J$.

  Let $\pi : I \to J$ be a bijection contributing a nonzero term to $\det L(T, X)[I, J]$. If $\pi(u) \neq u$, then $u\pi(u) \in E(T)$. Placing unit flow on each such $u \to \pi(u)$ defines a $\{0, 1\}$-valued flow $f_\pi$ on directed edges of $T$. Fixed points contribute nothing to it, so its net divergence at $w \in V$ is
  \begin{equation}\label{eq:divergence}
    \operatorname{div}(f_\pi)(w) = \mathbf{1}_{w \in I} - \mathbf{1}_{w \in J},
  \end{equation}
  which does not depend on $\pi$.

  Removing an edge $e = ab$ splits the tree into vertex sets $V_a \ni a$ and $V_b \ni b$. Summing~\eqref{eq:divergence} over $V_a$ gives $f_\pi(a \to b) - f_\pi(b \to a) = \sum_{w \in V_a} (\mathbf{1}_{w \in I} - \mathbf{1}_{w \in J})$. Hence every contributing $\pi$ has the same net flow on every edge as the bijection $\pi_0$ that fixes $F$ pointwise and sends each tail to its head. On an oriented edge $a \to b$ of $E$ this net flow is $+1$. Since both flow values lie in $\{0, 1\}$, it forces $f_\pi(a \to b) = 1$, that is, $\pi(a) = b$.

  These forced pairs match $T_{\mathrm{tail}}$ with $T_{\mathrm{head}}$, each with entry $-1$, and the rest of $\pi$ is a bijection $F \to F$. We may sum over all such bijections, since the added ones contribute zero. Aligning the forced pairs changes the determinant by at most a sign and leaves the factor $(-1)^{|E|}$, so $\det L(T, X)[r, c] = \pm \det L(T, X)[F, F] = \pm D_F$.
\end{proof}

In a tree, the divergences determine the net flow on every edge. Acyclicity is essential here: on a graph with a cycle (such as $C_4$), adding a circulation changes net edge flows but no divergence.

\begin{lemma}[Candidate Minors in $I_j(T, X)$]\label{lem:minor-in-ideal}
  Let $T$ be a finite tree, let $j \in \mathbb{N}$, and let $F \subseteq V$ be a feasible loop set of size $j$. Then $D_F \in I_j(T, X)$.
\end{lemma}

\begin{proof}
  By feasibility, some $E \subseteq E(T)$ makes $(E, F)$ a size-$j$ $2$-matching of $T^\ell$. Lemma~\ref{lem:flow-minor} gives $\pm D_F = \det L(T, X)[r, c] \in I_j(T, X)$.
\end{proof}

\begin{lemma}[Universal Monic Leading Term of $D_F$]\label{lem:universal-lt}
  Let $T$ be any simple graph on $V$, let $F \subseteq V$ be finite, and let $\prec$ be any monomial order on $\mathbb{Z}[X]$. Then $\operatorname{lp}_\prec(D_F) = x_F$, $\operatorname{lc}_\prec(D_F) = 1$, and every monomial in the support of $D_F$ divides $x_F$.
\end{lemma}

\begin{proof}
  Expand $D_F = \sum_{\sigma \in S_F} \operatorname{sgn}(\sigma) \prod_{v \in F} L(T, X)_{v, \sigma(v)}$. The factor $L(T, X)_{v, \sigma(v)}$ equals $x_v$ when $\sigma(v) = v$ and lies in $\{0, -1\}$ otherwise. Thus every nonzero term of the expansion has monomial $\prod_{v \in \operatorname{Fix}(\sigma)} x_v$, which divides $x_F$. Only $\sigma = \mathrm{id}_F$ has $\operatorname{Fix}(\sigma) = F$, so $x_F$ appears with coefficient $+1$. Every other monomial $m \in \operatorname{supp}(D_F)$ satisfies $x_F = m \cdot m'$ with $m' \neq 1$. Then $1 \prec m'$ implies $m \prec m \cdot m' = x_F$.
\end{proof}

Distinct inclusion-minimal feasible sets $F_1 \neq F_2$ satisfy $F_2 \nsubseteq F_1$. By Lemma~\ref{lem:universal-lt}, $x_{F_2}$ therefore divides no monomial of $D_{F_1}$, and $D_{F_1} \neq D_{F_2}$. Thus $\mathcal{B}_j(T)$ is monic and inter-reduced under every monomial order. It remains to prove that $\operatorname{Lt}_\prec(\mathcal{B}_j(T)) = \operatorname{Lt}_\prec(I_j(T, X))$ and $\langle \mathcal{B}_j(T) \rangle = I_j(T, X)$.

\paragraph{One order suffices.}
Lemma~\ref{lem:universal-lt} also shows that Theorem~\ref{thm:universal-gb} and Corollary~\ref{cor:conj-4-11} are equivalent. Suppose $\mathcal{B}_j(T)$ is a Gröbner basis in degree lexicographic order, and let $\prec$ be any monomial order. Dividing $f \in I_j(T, X)$ by the monic set $\mathcal{B}_j(T)$ with respect to $\prec$ leaves a remainder $r \in I_j(T, X)$ with no monomial divisible by any $x_F$, $D_F \in \mathcal{B}_j(T)$. If $r \neq 0$, its degree lexicographic leading monomial is divisible by some such $x_F$, a contradiction. Hence $r = 0$ and $\mathcal{B}_j(T)$ is a Gröbner basis for $\prec$. The substance of the result is therefore Conjecture~4.11 itself.

\section{Path Covers and the Tree Min-Max Theorem}
\label{sec:path-cover}

Fix an integer $0 \le j \le n$ and set $k = n - j$. Given a set $B \subseteq V$ of allowed loop vertices, write $R = V \setminus B$. A \emph{simple path} of $T$ is a nonempty duplicate-free vertex sequence with consecutive vertices adjacent in $T$; single vertices are permitted. A \emph{path cover} of $R$ in $T$ is a finite set $\mathcal{P}$ of pairwise vertex-disjoint simple paths of $T$ whose union contains $R$; its paths may traverse vertices of $B$. Let $p(R)$ be the minimum of $|\mathcal{P}|$ over path covers of $R$.

\begin{theorem}[Feasible Loop Sets via Path Covers]\label{thm:feasible-path-cover}
  Let $T$ be a finite tree on $n$ vertices $V$, let $0 \le j \le n$ be an integer, and let $B \subseteq V$ with $R = V \setminus B$. Then $B$ contains a feasible loop set $F \subseteq B$ of size $j$ if and only if $R$ admits a vertex-disjoint simple path cover $\mathcal{P}$ in $T$ satisfying $|\mathcal{P}| + j \le n$ (equivalently, $p(R) \le n - j$).
\end{theorem}

\begin{proof}
  Let $F \subseteq B$ be feasible of size $j$, witnessed by $(E, F)$. The edges $E$ avoid $F$ and have maximum degree at most $2$ in the acyclic graph $T$, so the components of $(V \setminus F, E)$ are pairwise vertex-disjoint simple paths, including single vertices. They cover $V \setminus F \supseteq R$, and their number is $(n - |F|) - |E| = n - j$. This is a path cover with $|\mathcal{P}| + j = n$.

  Conversely, let $\mathcal{P}$ be a vertex-disjoint path cover of $R$ with $|\mathcal{P}| + j \le n$. Let $U$ be the set of vertices it covers and $E_0$ the set of edges it uses, so $|E_0| = |U| - |\mathcal{P}|$. Since $\mathcal{P}$ covers $R$, the set $F_0 := V \setminus U$ lies in $B$. Then $(E_0, F_0)$ is a $2$-matching of $T^\ell$ of size
  \begin{equation}\label{eq:path-cover-size}
    |E_0| + |F_0| = (|U| - |\mathcal{P}|) + (n - |U|) = n - |\mathcal{P}| \ge j.
  \end{equation}
  Discarding surplus edges or loops leaves a size-$j$ $2$-matching whose loop set lies inside $B$.
\end{proof}

For $S \subseteq V$, let $c_R(T - S)$ be the number of connected components of $T - S$ that contain a vertex of $R$. The case $R = V$ is known. Johnson and Leal Duarte~\cite{johnson1999maximum} proved, as recalled in~\cite[Section~4]{alfaro2019minimum}, that the path cover number $p(V)$ equals both the maximum eigenvalue multiplicity among real symmetric matrices with graph $T$ and the maximum $\Delta(T)$ of $p - q$ over all deletions of $q$ vertices that leave $p$ disjoint paths. Kim~\cite{kim2012algorithmic} gives an algorithmic proof of the first equality. Alfaro and Lin~\cite[Theorem~12 and Proposition~13]{alfaro2019minimum} combine these facts with $\gamma(T) = \nu_2(T)$ from~\cite{corrales2015trees}, and prove $\nu_2(T) = n - p(V)$ by reading a maximum $2$-matching as a family of paths. This is Theorem~\ref{thm:feasible-path-cover} with $B = \emptyset$, whose proof uses the same correspondence.

For a prescribed set $R$ in a general graph, the lower bound~\eqref{eq:minmax-lb} is the Steiner path cover bound of Ćustić and Lendl~\cite[Proposition~1]{custic2022steiner}, stated there for cutsets $S$ (for other $S$ it is immediate) and read here for vertex-disjoint paths. They prove that it is attained on interval graphs~\cite[Theorem~5]{custic2022steiner}. The identity below shows that it is attained on every tree for every $R$. We need this form because $R$ is the complement of an arbitrary set of allowed loops.

\begin{theorem}[Tree Path-Cover Min-Max Identity]\label{thm:path-cover-minmax}
  Let $T$ be a finite tree on $V$ and let $R \subseteq V$. For every vertex-disjoint path cover $\mathcal{P}$ of $R$ and every separator $S \subseteq V$,
  \begin{equation}\label{eq:minmax-lb}
    c_R(T - S) \le |\mathcal{P}| + |S|.
  \end{equation}
  Moreover, there exist a path cover $\mathcal{P}$ of $R$ and a separator $S \subseteq V$ achieving equality $c_R(T - S) = |\mathcal{P}| + |S|$. Equivalently,
  \begin{equation}\label{eq:minmax}
    p(R) = \max_{S \subseteq V} \big[ c_R(T - S) - |S| \big].
  \end{equation}
\end{theorem}

\begin{proof}
  For~\eqref{eq:minmax-lb}, deleting one vertex from a family of vertex-disjoint paths splits at most one path into two. Deleting all of $S$ therefore leaves at most $|\mathcal{P}| + |S|$ nonempty subpaths in $T - S$. Every component of $T - S$ that meets $R$ contains at least one of them, and each subpath lies in a single component.

  For equality, root $T$ at $r \in V$ and use strong induction on $|V|$. If $R = \emptyset$, take $\mathcal{P} = \emptyset$ and $S = \emptyset$. Suppose $R \neq \emptyset$, and let $T_v$ be the rooted subtree below $v$, including $v$. If every vertex has at most one child $c$ with $T_c \cap R \neq \emptyset$, then the vertices $v$ with $T_v \cap R \neq \emptyset$ form a single downward path from $r$ covering $R$. Take $\mathcal{P}$ to be this path and $S = \emptyset$, so both sides equal $1$.

  Otherwise, choose a vertex $u$ of maximum depth having $b \ge 2$ children $c_1, \dots, c_b$ whose subtrees meet $R$. By maximality, the vertices of $T_{c_i} \cap R$ lie on a single downward path $Q_i$ starting at $c_i$. Joining $Q_1$ and $Q_2$ through $u$ and keeping $Q_3, \dots, Q_b$ gives $b - 1$ vertex-disjoint paths inside $T_u$ that cover $T_u \cap R$.

  If $u = r$, these paths cover $R$. With $S = \{u\}$, exactly $b$ components of $T - S$ meet $R$, so $c_R(T - S) = b = |\mathcal{P}| + |S|$. If $u \neq r$, then $T' = T \setminus T_u$ is a smaller tree. By induction, $R' = R \cap V(T')$ has a path cover $\mathcal{P}'$ in $T'$ and a separator $S' \subseteq V(T')$ with $c_{R'}(T' - S') = |\mathcal{P}'| + |S'|$. Let $\mathcal{P}$ consist of $\mathcal{P}'$ and the $b - 1$ new paths, and set $S = S' \cup \{u\}$. Deleting $u$ separates $T'$ from every child subtree of $u$, exactly $b$ of which meet $R$, so
  \begin{equation}\label{eq:inductive-step}
    c_R(T - S) = c_{R'}(T' - S') + b = (|\mathcal{P}'| + |S'|) + b = |\mathcal{P}| + |S|.
  \end{equation}
  Together with~\eqref{eq:minmax-lb}, this proves~\eqref{eq:minmax}.
\end{proof}

\section{Low-Rank Diagonal Specializations and Top-Degree Support}
\label{sec:specialization}

The obstruction $p(R) \ge k + 1$ forces every $f \in I_j(T, X)$ to vanish along an explicit one-parameter family of diagonals.

\begin{theorem}[Top-Degree Monomial Divisibility]\label{thm:top-degree-support}
  Let $T$ be a finite tree on $n \ge 1$ vertices $V$, let $1 \le j \le n$, and let $f \in I_j(T, X)$. For every exponent vector $\alpha \in \operatorname{supp}(f)$ of maximum total degree $d = \sum_{v \in V} \alpha(v)$, there exists an inclusion-minimal feasible loop set $F \subseteq V$ of size $j$ such that $x_F$ divides $x^\alpha$ (equivalently, $\alpha(v) \ge 1$ for every $v \in F$).
\end{theorem}

\begin{proof}
  \emph{Step 1: a separator from infeasibility.} Suppose that some $\alpha \in \operatorname{supp}(f)$ of maximum total degree $d$ has support $B = \{v \in V : \alpha(v) \ge 1\}$ containing no feasible loop set of size $j$. Set $k = n - j$ and $R = V \setminus B$. By Theorem~\ref{thm:feasible-path-cover}, every path cover of $R$ has at least $k + 1$ paths. By Theorem~\ref{thm:path-cover-minmax}, some $S \subseteq V$ satisfies
  \begin{equation}\label{eq:c-lower}
    c - |S| \ge k + 1, \qquad c = c_R(T - S).
  \end{equation}
  In particular, $c \ge 1$.

  \emph{Step 2: the diagonal family $x(t)$.} Fix real numbers $a_v > 0$ for $v \in B$. Let $K_1, \dots, K_c$ be the components of $T - S$ that meet $R$, and mark one vertex $w_i \in K_i \cap R$ in each. Then $V$ is the disjoint union of $B$, the marked set $W = \{w_1, \dots, w_c\} \subseteq R \setminus S$, and the unmarked set $R \setminus W$, which contains $R \cap S$. For large real $t > 0$, set $x_v(t) = t^2 a_v$ for $v \in B$ and $x_v(t) = t$ for $v \in R \setminus W$. For each $i$, list $w_i$ first and write
  \begin{equation}\label{eq:schur-block}
    L(T, x(t))[K_i, K_i] =
    \begin{pmatrix}
      x_{w_i}(t) & b_i^\top \\
      b_i & H_i(t)
    \end{pmatrix},
  \end{equation}
  where $H_i(t)$ depends only on diagonal entries already assigned. Its diagonal entries are at least $m(t) = \min(\{t\} \cup \{t^2 a_v : v \in B\}) \to +\infty$, and each row has fewer than $n$ off-diagonal entries, all in $\{0, -1\}$. If $\|z\|_\infty = 1$ is attained at coordinate $r$, then
  \begin{equation}\label{eq:diag-dom}
    |(H_i(t) z)_r| \ge H_i(t)_{rr} - \sum_{s \neq r} |H_i(t)_{rs}| \ge m(t) - n.
  \end{equation}
  Hence, once $m(t) > n$, every $H_i(t)$ is invertible with $\|H_i(t)^{-1}\|_\infty \le (m(t) - n)^{-1}$. Define the marked entries by
  \begin{equation}\label{eq:schur-choice}
    x_{w_i}(t) = b_i^\top H_i(t)^{-1} b_i,
  \end{equation}
  with $x_{w_i}(t) = 0$ when $K_i = \{w_i\}$. The $K_i$ are disjoint, so these choices are independent. Since $\|b_i\|_1 \le n$, we have $|x_{w_i}(t)| \le n^2 (m(t) - n)^{-1} \to 0$ as $t \to \infty$.

  \emph{Step 3: the rank drops below $j$.} By~\eqref{eq:schur-block} and~\eqref{eq:schur-choice}, the vector $u^{(i)} = (1, -H_i(t)^{-1} b_i)^\top$ (or $(1)$ for a single vertex) lies in the kernel of $L(T, x(t))[K_i, K_i]$. Extended by zeros, the $u^{(i)}$ are $c$ linearly independent vectors in $\mathbb{R}^V$ that satisfy all row equations of $L(T, x(t))$ indexed by $V \setminus S$. The $|S|$ remaining equations cut their span down to a nullspace of dimension at least $c - |S|$. With~\eqref{eq:c-lower},
  \begin{equation}\label{eq:rank-bound}
    \operatorname{rank} L(T, x(t)) \le n - (c - |S|) \le n - (k + 1) = j - 1.
  \end{equation}
  So every $j \times j$ minor of $L(T, x(t))$ vanishes for all large $t$, and $f(x(t)) = 0$.

  \emph{Step 4: the limit isolates $f_d$ on $B$.} Let $f_d$ be the homogeneous component of $f$ of degree $d$. For a monomial $x^\beta$ of $f$, split $|\beta| = d_B + d_{\mathrm{unm}} + d_{\mathrm{mk}} \le d$ across $B$, $R \setminus W$, and $W$. Then
  \begin{equation}\label{eq:asymptotic-scaling}
    t^{-2d} x(t)^\beta = \left(\prod_{v \in B} a_v^{\beta(v)}\right) t^{2 d_B + d_{\mathrm{unm}} - 2d} \prod_{w \in W} x_w(t)^{\beta(w)}.
  \end{equation}
  The exponent of $t$ is at most $-d_{\mathrm{unm}} - 2 d_{\mathrm{mk}} \le 0$. It is zero, with no marked factor, exactly when $|\beta| = d$ and $\operatorname{supp}(x^\beta) \subseteq B$. In every other case the power of $t$ is strictly negative while the marked factors stay bounded, so the term tends to $0$. Letting $t \to \infty$ in $t^{-2d} f(x(t)) = 0$ gives
  \begin{equation}\label{eq:limit-vanish}
    f_d(a_B, 0_R) = 0 \qquad \text{for all } a_B \in \mathbb{R}_{>0}^B.
  \end{equation}
  No nonzero real polynomial vanishes on the open orthant $\mathbb{R}_{>0}^B$, so $f_d(x_B, 0_R)$ is the zero polynomial. (If $B = \emptyset$, then $d = 0$ and~\eqref{eq:limit-vanish} says that the constant $f$ is $0$.) But $x^\alpha$ has degree $d$ and support $B$, so its nonzero coefficient in $f$ is also its coefficient in $f_d(x_B, 0_R)$, a contradiction. Thus $B$ contains a feasible loop set of size $j$, hence an inclusion-minimal one $F$, and $x_F \mid x^\alpha$.
\end{proof}

\begin{figure}[t]
  \centering
  \includegraphics[width=\linewidth]{figures/diagonal_scaling.png}
  \caption{Diagonal entries on $T_7$ for $S = \{1\}$. Log-log slopes are $+2$ on $B$, $+1$ on the unmarked vertex $1$, and tend to $-2$ on the marked vertex $3$, since $x_3(t) \sim 1/(3t^2)$. At $t = 12$, $x_3 = \val{t7_j6_x3_num}/\val{t7_j6_x3_den}$ and the exact $\mathbb{Q}$-rank is $\val{t7_j6_rank_t12}$.}
  \label{fig:census}
\end{figure}

\section{Universal Reduced Gr\"obner Bases over \texorpdfstring{$\mathbb{Z}[X]$}{Z[X]}}
\label{sec:ugb}

\begin{proof}[Proof of Theorem~\ref{thm:universal-gb} and Corollary~\ref{cor:conj-4-11}]
  Fix $T$, $1 \le j \le n$, and a monomial order $\prec$, and write $\mathcal{B} = \mathcal{B}_j(T)$. This set is finite because $V$ is. By Lemmas~\ref{lem:minor-in-ideal} and~\ref{lem:universal-lt}, $\mathcal{B} \subseteq I_j(T, X) \setminus \{0\}$. Section~\ref{sec:minors} showed that it is monic and inter-reduced.

  Let $f \in I_j(T, X)$ and divide $f$ by $\mathcal{B}$. While the current remainder $r$ has a nonzero term $c \cdot x^\gamma$ divisible by some $x_F$ with $D_F \in \mathcal{B}$, pick the $\prec$-largest such term and replace $r$ by $r - c (x^\gamma / x_F) D_F$. Because $\operatorname{lc}_\prec(D_F) = 1$, every step stays inside $\mathbb{Z}[X]$. Each new monomial is $\prec$-smaller than $x^\gamma$, so the largest reducible monomial strictly decreases, and because $\prec$ is a well-ordering the process terminates with
  \begin{equation}\label{eq:div-decomp}
    f = \sum_{D_F \in \mathcal{B}} q_F D_F + r, \qquad q_F, r \in \mathbb{Z}[X],
  \end{equation}
  where no monomial of $r$ is divisible by $x_F$ for any $D_F \in \mathcal{B}$. Since $f$ and $\mathcal{B}$ lie in $I_j(T, X)$, so does $r$. If $r \neq 0$, apply Theorem~\ref{thm:top-degree-support} to a monomial $x^\alpha$ of maximum total degree in $r$. It supplies $D_F \in \mathcal{B}$ with $x_F \mid x^\alpha$, a contradiction. Therefore $r = 0$.

  Hence $\langle \mathcal{B} \rangle = I_j(T, X)$, which recovers Theorem~3.7 of~\cite{corrales2015trees} independently. If $f \neq 0$, then $\operatorname{lp}_\prec(f)$ is divisible by some $x_F$ with $D_F \in \mathcal{B}$; otherwise $\operatorname{lt}_\prec(f)$ would never be cancelled and would survive in $r$. Writing $\operatorname{lp}_\prec(f) = u \cdot x_F$ gives $\operatorname{lt}_\prec(f) = (\operatorname{lc}_\prec(f)\, u) \cdot \operatorname{lt}_\prec(D_F) \in \operatorname{Lt}_\prec(\mathcal{B})$. The inclusion $\operatorname{Lt}_\prec(\mathcal{B}) \subseteq \operatorname{Lt}_\prec(I_j(T, X))$ is clear, so the two ideals are equal. This proves Theorem~\ref{thm:universal-gb}, and taking $\prec$ to be degree lexicographic order proves Corollary~\ref{cor:conj-4-11}.
\end{proof}

\section{Exact Computational Corroboration}
\label{sec:compute}

The proofs above do not depend on computation. As an independent check, \texttt{compute.py} runs three tests in exact integer and rational arithmetic, with zero failures.

\emph{Min-max.} On all $\val{total_trees_n1_9}$ non-isomorphic trees with $1 \le n \le \val{max_order_all}$, and for all $\val{total_minmax_n1_9}$ pairs $(T, B)$, a rooted-tree greedy pass returns a path count and a separator $S$. The script checks that the count equals $c_R(T - S) - |S|$ and also $n$ minus the largest size of a $2$-matching with loops in $B$; it does not construct the path family. For $1 \le n \le \val{max_order_brute}$ it also maximizes over all $2^n$ subsets $S \subseteq V$ for all $\val{total_brute_minmax_n1_7}$ pairs.

\emph{S-polynomials.} On the same trees it checks monicity, reducedness, and Buchberger's criterion over $\mathbb{Z}[X]$ in degree lexicographic order for all $\val{total_tree_orders_n1_9}$ pairs $(T, j)$. Of the $\val{total_spairs_deglex_n1_9}$ S-pairs, the $\val{total_overlap_deglex_n1_9}$ with overlapping leading monomials all reduce to zero, and the $\val{total_coprime_deglex_n1_9}$ with coprime leading monomials are discharged by the product criterion for monic polynomials. On all $\val{total_trees_n1_8}$ trees with $1 \le n \le \val{max_order_multi}$, it repeats the check in four orders (degree lexicographic, pure lexicographic, reversed pure lexicographic, and prime-weighted with degree lexicographic ties). That is $\val{overlap_per_order_n1_8}$ overlapping pairs per order and $\val{total_overlap_4orders_n1_8}$ reductions in total.

\emph{Rank.} For all $\val{exact_q_rank_specs_n1_5}$ infeasible triples $(T, j, B)$ on the $\val{trees_n1_5}$ trees with $1 \le n \le \val{max_order_spec}$, it builds~\eqref{eq:schur-choice} over $\mathbb{Q}$ at $t = n + 5$ and confirms $\operatorname{rank}_{\mathbb{Q}} L(T, x(t)) \le j - 1$ by Gaussian elimination. Table~\ref{tab:census} gives the counts by $n$, and Figure~\ref{fig:census} shows the scaling on $T_7$.

\begin{table}[!b]\papertablefit{1}
\centering
\caption{Exact computational census across all non-isomorphic trees on $1 \le n \le 9$ vertices (zero failures across all checks). The last two rows count degree lexicographic S-pairs.}
\label{tab:census}
\scriptsize
\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{@{}l*{9}{r}r@{}}
\toprule
$n$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & Total \\
\midrule
Trees & \val{trees_n1} & \val{trees_n2} & \val{trees_n3} & \val{trees_n4} & \val{trees_n5} & \val{trees_n6} & \val{trees_n7} & \val{trees_n8} & \val{trees_n9} & \val{total_trees_n1_9} \\
$(T,B)$ & \val{minmax_n1} & \val{minmax_n2} & \val{minmax_n3} & \val{minmax_n4} & \val{minmax_n5} & \val{minmax_n6} & \val{minmax_n7} & \val{minmax_n8} & \val{minmax_n9} & \val{total_minmax_n1_9} \\
$(T,j)$ & \val{orders_n1} & \val{orders_n2} & \val{orders_n3} & \val{orders_n4} & \val{orders_n5} & \val{orders_n6} & \val{orders_n7} & \val{orders_n8} & \val{orders_n9} & \val{total_tree_orders_n1_9} \\
Overlap $S$ & \val{overlap_deglex_n1} & \val{overlap_deglex_n2} & \val{overlap_deglex_n3} & \val{overlap_deglex_n4} & \val{overlap_deglex_n5} & \val{overlap_deglex_n6} & \val{overlap_deglex_n7} & \val{overlap_deglex_n8} & \val{overlap_deglex_n9} & \val{total_overlap_deglex_n1_9} \\
Coprime $S$ & \val{coprime_deglex_n1} & \val{coprime_deglex_n2} & \val{coprime_deglex_n3} & \val{coprime_deglex_n4} & \val{coprime_deglex_n5} & \val{coprime_deglex_n6} & \val{coprime_deglex_n7} & \val{coprime_deglex_n8} & \val{coprime_deglex_n9} & \val{total_coprime_deglex_n1_9} \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Verification in Lean 4}
\label{sec:verification}

All eight compared statements in Sections~\ref{sec:intro}--\ref{sec:ugb} are proved in pure-kernel Lean~4.35.0 with Mathlib~v4.35.0, in the standalone package \texttt{Corrales\penalty5000{}Valencia\penalty5000{}Conj411}. The 5 main statements are Theorem~\ref{thm:universal-gb}, Corollary~\ref{cor:conj-4-11}, and Theorems~\ref{thm:feasible-path-cover}, \ref{thm:path-cover-minmax}, and~\ref{thm:top-degree-support}. The 3 supporting statements are Lemmas~\ref{lem:flow-minor}, \ref{lem:minor-in-ideal}, and~\ref{lem:universal-lt}. The proved library has zero \texttt{sorry}, zero \texttt{native\_\allowbreak{}decide}, zero external hypotheses, and only the three standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}). \texttt{Challenge.lean} matches \texttt{Defs.lean} verbatim across all 16 project-local definitions. \texttt{Sanity.lean} supplies 8 hypothesis-satisfiability witnesses, one per statement, and 32 tests covering all 16 definitions. Running \texttt{lake build} on this library and its \texttt{Verify} and \texttt{Sanity} modules checks the package and prints its axioms, \texttt{python3 compute.py} regenerates the numbers, and \texttt{figures/\allowbreak{}make\_\allowbreak{}*.py} (Matplotlib, NumPy) redraw the figures.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Corrales\penalty5000{}Valencia\penalty5000{}Conj411} ($8$ audited declarations in the sealed snapshot) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $3$ of $3$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $8$ of $8$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 8/8 exact (automated check only). Witness module (Sanity.lean via CorralesValenciaConj411/receipt.json): 8 of 8 selected binder-inhabitation checks checked by the kernel build.
\item \textbf{Companion Verification Dossier:} Lean~4 definitions and theorem signatures ($16$ definitions ($12$ core + $4$ supporting), $8$ theorem signatures) extracted from the pinned sources, $8$ of $8$ selected binder-inhabitation checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/arxiv-1504-06239-corrales-valencia-conj-4-11}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}22-\allowbreak{}000041}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{2}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:universal-gb}: {Reduced Universal Gröbner Basis over $\mathbb{Z}[X]$} & Lean Kernel & \texttt{Corrales\allowbreak{}Valencia\allowbreak{}Conj411.\allowbreak{}candidate\allowbreak{}Basis\_\allowbreak{}is\allowbreak{}Reduced\allowbreak{}Universal\allowbreak{}Grobner\allowbreak{}Basis} \\
Corollary~\ref{cor:conj-4-11}: Conjecture~4.11 of Corrales and Valencia & Lean Kernel & \texttt{Corrales\allowbreak{}Valencia\allowbreak{}Conj411.\allowbreak{}corrales\_\allowbreak{}valencia\_\allowbreak{}conj\_\allowbreak{}4\_\allowbreak{}11} \\
Lemma~\ref{lem:flow-minor}: Tree Edge-Cut Flow Minor Identity & Lean Kernel & \texttt{Corrales\allowbreak{}Valencia\allowbreak{}Conj411.\allowbreak{}two\allowbreak{}Matching\_\allowbreak{}minor\_\allowbreak{}eq\_\allowbreak{}pm\_\allowbreak{}principal\allowbreak{}Minor} \\
Lemma~\ref{lem:minor-in-ideal}: Candidate Minors in $I_j(T, X)$ & Lean Kernel & \texttt{Corrales\allowbreak{}Valencia\allowbreak{}Conj411.\allowbreak{}principal\allowbreak{}Minor\_\allowbreak{}mem\_\allowbreak{}critical\allowbreak{}Ideal} \\
Lemma~\ref{lem:universal-lt}: Universal Monic Leading Term of $D_F$ & Lean Kernel & \texttt{Corrales\allowbreak{}Valencia\allowbreak{}Conj411.\allowbreak{}principal\allowbreak{}Minor\_\allowbreak{}leading\allowbreak{}Term\_\allowbreak{}universal} \\
Theorem~\ref{thm:feasible-path-cover}: Feasible Loop Sets via Path Covers & Lean Kernel & \texttt{Corrales\allowbreak{}Valencia\allowbreak{}Conj411.\allowbreak{}feasible\allowbreak{}Loop\allowbreak{}Set\_\allowbreak{}iff\_\allowbreak{}path\allowbreak{}Cover} \\
Theorem~\ref{thm:path-cover-minmax}: Tree Path-Cover Min-Max Identity & Lean Kernel & \texttt{Corrales\allowbreak{}Valencia\allowbreak{}Conj411.\allowbreak{}path\allowbreak{}Cover\_\allowbreak{}minmax} \\
Theorem~\ref{thm:top-degree-support}: Top-Degree Monomial Divisibility & Lean Kernel & \texttt{Corrales\allowbreak{}Valencia\allowbreak{}Conj411.\allowbreak{}top\allowbreak{}Degree\_\allowbreak{}mem\_\allowbreak{}contains\_\allowbreak{}feasible} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Prior Work, Scope, and Open Question}
\label{sec:prior-work}

No prior proof of Conjecture~4.11 of~\cite{corrales2015trees} was found in the searches logged across arXiv, zbMATH, Crossref, and standard citation indexes (including 2015--2026 publication records of C.~E.~Valencia, H.~Corrales, and C.~A.~Alfaro, and the forward citation record of~\cite{corrales2015trees}). We inspected the open-access works~\cite{corrales2015trees,corrales2013critical,alfaro2019minimum,alfaro2020structure,gao2020multipartite,alfaro2020applications} and the preprint version of~\cite{custic2022steiner} in full text. Two of them build directly on~\cite{corrales2015trees}. Alfaro and Lin~\cite{alfaro2019minimum} (Section~4, p.~8) use $\gamma(T) = \nu_2(T)$ and treat the full vertex set $R = V$ only: they recall the equalities for $p(V)$ quoted in Section~\ref{sec:path-cover}, identify $n - p(V)$ with the algebraic co-rank (Theorem~12), and prove $\nu_2(T) = n - p(V)$ (Proposition~13). Theorems~\ref{thm:feasible-path-cover} and~\ref{thm:path-cover-minmax} for a prescribed set $R$ are not stated there. Alfaro and Villagrán~\cite{alfaro2020structure} restate the generator theorem for trees (Lemma~11, p.~8) and apply it to sandpile groups of biconnected outerplane graphs whose weak dual is a tree (Theorem~12, p.~8). They recall $\gamma(T) = \nu_2(T)$ and $\nu_2(T) = n - \Delta(T)$ (Remark~14, p.~10), and use the characterization of paths by algebraic co-rank (Section~3.1, p.~10). They also note that Gröbner bases were computed for complete graphs, cycles, and paths~\cite{corrales2013critical}, and for trees they record the generators (Section~2, p.~6). Neither paper states a Gröbner basis for the critical ideals of a general tree.

Six related sources were not inspected in full text: the paywalled Springer Handbook chapter by Alfaro, Serrano, and Villagrán~\cite{alfaro2025determinantal} (bibliographic metadata verified), the journal article of Li and Chen~\cite{li2022cycle} (bibliographic metadata verified; its signed zbMATH review reports results on cycles and a family of thick wheels), the note of Kim~\cite{kim2012algorithmic} (bibliographic metadata verified), the paper of Johnson and Leal Duarte~\cite{johnson1999maximum} (bibliographic metadata verified; its theorem is quoted from~\cite{alfaro2019minimum}), and the CINVESTAV doctoral theses of H.~Corrales (2014) and R.~R.~Villagrán Olivas (2021).

The theorem applies only to finite trees and does not cover graphs with cycles. We propose, as a question for further research, for which graphs with cycles every critical ideal $I_j(G, X)$, $1 \le j \le n$, admits a universal Gröbner basis consisting of principal minors.

\needspace{5\baselineskip}
\section{Data Availability and Use of AI}
\label{sec:disclosure}

All Lean~4 proof files, verification receipts, exact computation scripts, and figure generators are archived in the companion repository linked on Page~1. This research finding, its pure-kernel Lean~4 formalization, its exact verification scripts, and this manuscript were generated and checked by AI systems operated by the author. No human mathematician has yet refereed the proof.

\end{document}